\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[expansion=false]{microtype}
\usepackage[pdfusetitle,hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}[section]

\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}

\newcommand{\G}{\mathfrak G}
\newcommand{\OO}{\mathcal O}
\newcommand{\II}{\mathcal I}
\newcommand{\Fl}{\mathrm{Fl}}
\newcommand{\PP}{\mathbb P}
\title{A positive monomial-counting formula for Grothendieck structure constants of the flag variety}

\author{Matthew J. Samuel}
\date{}
\begin{document}
\begin{abstract}
We give an explicit positive monomial-counting formula for products of
single $\beta$-Grothendieck polynomials. For
$d=\ell(w)-\ell(u)-\ell(v)\ge0$, the structure constant
$c^w_{uv}(\beta)$ is $\beta^d$ times the cardinality of a finite set of
module monomials. This set consists of the distinct leading monomials
of nonzero vectors in the kernel of an explicit matrix, so the counted
objects are defined by a finite linear-algebra construction. The proof
uses Brion's vanishing theorem and a finite linear projection of a
triple intersection of Schubert varieties. The matrix requires only
generators and relations of a boundary ideal over a polynomial ring in
$d+1$ variables.
\end{abstract}
\maketitle

\section{The positive monomial-counting formula}
Let $\G^\beta_u$ be the single $\beta$-Grothendieck polynomial of Fomin
and Kirillov \cite{fomin1994grothendieck}, with the ordinary Grothendieck
polynomial at $\beta=-1$ and the Schubert polynomial at $\beta=0$.
Write
\[
 \G^\beta_u\G^\beta_v=\sum_{w\in S_\infty}c^w_{uv}(\beta)\G^\beta_w,
 \qquad d=\ell(w)-\ell(u)-\ell(v).
\]
We give an explicit formula for each coefficient. Choose $n\ge2$
with $u,v,w\in S_n$, extending permutations by fixed points.
For $d\ge0$, Section~\ref{sec:comp} constructs a matrix $D$ from the
three permutations. Its columns are labeled by module monomials
$t^\alpha e_i$, where $i$ indexes a generator of a boundary ideal
and $\alpha$ records a monomial in the projection coordinates.
Fix any total order on the labels.

\begin{theorem}[Positive monomial-counting formula]\label{th:main}
For $d\ge0$, let $\mathcal B$ consist of the labels whose columns
in $D$ lie in the span of the strictly earlier columns. Then
\[
 \boxed{\displaystyle c^w_{uv}(\beta)=\beta^d|\mathcal B|.}
\]
For $d<0$ the coefficient is zero.
\end{theorem}

Equivalently, $\mathcal B$ consists of the distinct leading monomials
of nonzero vectors in $\ker D$, taking the last nonzero coordinate
as the leading one. Each monomial contributes once. The presentation
and order may change the labels but not their count.

The proof starts with Brion's interpretation of the signed coefficient
as the dimension of a space of sections \cite{brion2002positivity}.
We use its dual, a top cohomology group, so that a single presentation
matrix suffices in place of a free resolution.
The specialization $d=0$ is ordinary Schubert multiplication; Lam gives
a general counting rule for that classical case, and Spink--Tewari give
a combinatorially nonnegative formula \cite{splitLam,splitST}. The additional
$K$-theoretic content here is the case $d>0$. Our earlier work gave
positive formulas for mixed and equivariant ordinary Schubert products
via variable splitting \cite{splitDoubleRule}; the present rule instead
counts module monomials in a boundary-ideal presentation.

\section{The geometric coefficient formula}\label{sec:geometry}
Let $X=\Fl_n=GL_n/B$, with $B$ upper triangular and $B^-$ lower
triangular. For $w\in S_n$ let $X_w=\overline{BwB/B}$ have
dimension $\ell(w)$, and let $X^u=\overline{B^-uB/B}$ have codimension
$\ell(u)$. Let $\partial X_w=X_w\setminus BwB/B$ and
$\partial X^u=X^u\setminus B^-uB/B$ be their boundaries, with reduced
structure. Pl\"ucker coordinates $p_I$, $I\subseteq[n]$, $1\le|I|\le n-1$,
embed $X$ in $\prod_k\PP(\wedge^k\mathbb C^n)$. Write
$L_\rho=\OO(1,\dots,1)$, which is ample, and $w[k]=\{w(1),\dots,w(k)\}$.
In these coordinates,
\[
X_w=\{p_I=0 \text{ unless } I\le w[k]\},\qquad
X^u=\{p_I=0 \text{ unless } I\ge u[k]\},
\]
with Gale order on $k$-subsets. Within these varieties the open cells are
$\{\prod_k p_{w[k]}\ne0\}$ and $\{\prod_k p_{u[k]}\ne0\}$, respectively.

At $\beta=-1$ the polynomials represent $[\OO_{X^u}]$ in $K(X)$
\cite{lascoux1982hopf,lenart2007pieri}. To see why the polynomial
coefficient agrees with the flag variety coefficient, first take
$N\ge n$ large enough to contain the finite product expansion.
Restrict from $\Fl_N$ to $\Fl_n$ by completing a flag with the
standard coordinate spaces. The polynomial representatives indexed
by $S_n$ restrict to the same representatives by stability. For
$r\notin S_n$ some $k\ge n$ has $r[k]\ne[k]$, so $X^r$ misses this
copy of $\Fl_n$ by the Pl\"ucker conditions and its class restricts to zero.
With $\deg x_i=1$ and $\deg\beta=-1$, $\G^\beta_u$ is homogeneous
of degree $\ell(u)$. Hence $c^w_{uv}(\beta)=0$ for $d<0$ and
$c^w_{uv}(\beta)=(-\beta)^d c^w_{uv}(-1)$ otherwise.

Assume $d\ge0$. For independent general $g,\gamma\in GL_n$, put
\[
Z=X^u\cap gX^v\cap\gamma X_w,\qquad
\partial_w=Z\cap\gamma\partial X_w.
\]
Let $\II_{\partial_w}\subseteq\OO_Z$ be the ideal sheaf of $\partial_w$.
Then $Z$ is empty or of pure dimension $d$.

Brion's coefficient formula and vanishing theorem give the signed
cohomology expression below; the dualizing-sheaf formulation follows
from Serre duality. See \cite[Lemma~2, Lemma~4, Corollary~2,
Theorem~3]{brion2002positivity}.
\begin{proposition}[Geometric coefficient formula]\label{prop:geometric}
With the convention that both dimensions are zero for $Z=\varnothing$,
\[
(-1)^dc^w_{uv}(-1)=h^d(Z,\II_{\partial_w})=
h^0\bigl(Z,\mathcal{H}om_{\OO_Z}(\II_{\partial_w},\omega_Z)\bigr),
\]
and the sheaf on the right has no higher cohomology.
\end{proposition}

\section{Construction of the matrix}\label{sec:comp}
Work over $K=\mathbb Q(g_{ij},\gamma_{ij}:1\le i,j\le n)$, so that no numerical
choice of a general translate is required. Cohomology commutes with
field extension; one may embed $K$ in $\mathbb C$ by choosing
algebraically independent entries in the open set of general translates.

\begin{enumerate}
\item \emph{Form the two ideals.} In the Segre embedding write
$q_{I_1,\ldots,I_{n-1}}=\prod_k p_{I_k}$, $|I_k|=k$.
Compute the saturated homogeneous ideal $I$ of $Z$ in $S=K[q]$.
Impose the flag equations and the Schubert conditions of
Section~\ref{sec:geometry}, evaluating the $v$ and $w$ conditions
on $g^{-1}V_\bullet$ and $\gamma^{-1}V_\bullet$, respectively.
Adjoin the equations defining the $q$'s, eliminate the $p$'s and
saturate by $(q)$. Indeed, elimination takes the subring of equal
multidegrees, and on each chart $q_{I_1,\ldots,I_{n-1}}\ne0$ the
ratios of the $q$'s recover the affine coordinates of every factor.
If $I=(1)$ take $D$ to have no columns and stop.
Compute $J$ in the same way, replacing $\gamma X_w$ by its reduced
boundary: intersect the ideals for the $\gamma X_r$ with $r\lessdot w$ in Bruhat order
\emph{before} adding the other two Schubert conditions. Use the unit
ideal for an empty intersection of ideals. Thus $M=J/I$ sheafifies
to $\II_{\partial_w}$, with $J=S$ if $\partial_w$ is empty.

\item \emph{Choose a projection.} Put $R=S/I$. Choose linear forms
$t_0,\ldots,t_d$ in the $q$'s such that $R/(t_0,\ldots,t_d)$ is
finite-dimensional over $K$. Test this by looking for a pure power
of every variable in the initial ideal of $I+(t_0,\ldots,t_d)$.
Enumerating integer coefficient arrays by increasing height terminates
by linear Noether normalization. Then $R$ is finite over
$A=K[t_0,\ldots,t_d]$.

\item \emph{Find generators and relations.} Compute a graded presentation
\[
 \bigoplus_j A(-b_j)\ \xrightarrow{\,P\,}\
 \bigoplus_i A(-a_i)\ \longrightarrow M\longrightarrow0 .
\]
Concretely, lift the standard monomials of $R/(t_0,\ldots,t_d)$.
They generate $R$ over $A$ by induction on degree. Multiply them by
homogeneous generators of $J$ to obtain generators $m_i$ of $M$ of
degrees $a_i$. For $r$ such generators, let $F_1,\ldots,F_s$ generate
$(I,T_0-t_0,\ldots,T_d-t_d)$ in $K[q,T]$. Project the syzygy module of
$(m_1,\ldots,m_r,F_1,\ldots,F_s)$ onto its first $r$ coordinates,
using polynomial lifts of the $m_i$. Intersect the result with
$K[T]^r$ by a module Gr\"obner basis eliminating $q$. A vector $h(T)$
belongs to this intersection exactly when $\sum_i h_i(t)m_i=0$ in $R$.
Thus, identifying $T_k$ with $t_k$, homogeneous generators give all
columns needed for $P$, with $\deg P_{ij}=b_j-a_i$ for nonzero entries.

\item \emph{Build the matrix and count.} For $d>0$ use the ordinary
monomial bases to write the following map as a matrix $D$ over $K$:
\[
 \bigoplus_i A_{a_i-d-1}\ \longrightarrow\
 \bigoplus_j A_{b_j-d-1},\qquad
 (f_i)_i\longmapsto\left(\sum_i P_{ij}f_i\right)_j .
\]
Here $A_r=0$ for $r<0$. Thus column $(i,t^\alpha)$ lists the
coefficients of $P_{ij}t^\alpha$ in each output block $j$.
For $d=0$ instead use $D=P(1)^{\mathsf T}$, one column per generator.
Identify the column label $(i,t^\alpha)$ with the module monomial
$t^\alpha e_i$, and use $e_i$ for $d=0$. Read the columns in the
chosen order, retaining the label of each nonpivot column.
\end{enumerate}

\begin{proof}[Proof of Theorem~\ref{th:main}]
The case $d<0$ follows from homogeneity. For $d\ge0$ and $Z$ empty,
both sides vanish by Proposition~\ref{prop:geometric} and the construction.
Suppose $Z$ is nonempty.
The chosen forms give a finite morphism $\pi:Z\to\PP^d_K$.
Sheafifying the presentation over $A$ presents
$\pi_*\II_{\partial_w}$: on $t_k\ne0$ both descriptions use the
degree-zero part of $M[t_k^{-1}]$. Since $\pi$ is finite, cohomology
is unchanged by this pushforward. Right exactness of $H^d$ gives
\[
 \bigoplus_j H^d(\OO(-b_j))\longrightarrow
 \bigoplus_i H^d(\OO(-a_i))\longrightarrow
 H^d(Z,\II_{\partial_w})\longrightarrow0
\]
on projective space. For $d>0$, the perfect pairing on projective space identifies
$H^d(\OO(-a))^*$ with $A_{a-d-1}$, compatibly with multiplication
\cite[Ch.~III, Theorem~5.1]{splitHartshorne}. For $d=0$ the single
chart $t_0=1$ trivializes every twist. In either case the dual of the
first map is $D$, so the desired section space is isomorphic to
$\ker D$. A monomial is last in a nonzero kernel vector exactly
when its column is a linear combination of strictly earlier columns:
normalize its coefficient to $1$ and read the resulting dependence
in either direction. Thus $\mathcal B$ indexes precisely the nonpivot
columns, one for each free coordinate of $\ker D$.
By Proposition~\ref{prop:geometric},
\[
 |\mathcal B|=\dim_K\ker D=h^d(Z,\II_{\partial_w})=(-1)^dc^w_{uv}(-1).
\]
Multiplication by $\beta^d$ gives the stated formula.
\end{proof}

\begin{example}\label{ex:hand}
In $S_3$ we have
$\G^\beta_{132}\G^\beta_{213}=\G^\beta_{231}+\G^\beta_{312}+\beta\,\G^\beta_{321}$.
Take $u=132$, $v=213$ and $w=321$, so $d=1$ and $X_w=X$.
\begin{itemize}
\item $X^{132}=\{p_{12}=0\}=\{e_3\in V_2\}$.
\item $gX^{213}=\{V_1\subseteq H\}$ for a general plane $H$ not containing
$e_3$.
\item $Z$ is the pencil of planes $V_2\ni e_3$, with $V_1=V_2\cap H$. Thus
$Z\cong\PP^1$, and both Pl\"ucker maps are linear, so
$L_\rho|_Z=\OO(2)$.
\end{itemize}
Specialize $\gamma$ to the identity, so the open cell is
$p_3p_{23}\ne0$. Write $H$ as $x_3=ax_1+bx_2$. Parametrize
$V_1$ by $[s:t:as+bt]$ and take $V_2=\langle V_1,e_3\rangle$.
The Segre coordinates span $U=s^2$, $V=st$, $W=t^2$, so after
eliminating linear equations we have
\[
 R=K[U,V,W]/(V^2-UW),\qquad
 \delta=p_3p_{23}=aV+bW,\qquad M=\delta R .
\]
Indeed $t(as+bt)$ has two simple zeros for $a\ne0$, so
$\II_{\partial_w}\cong\OO_{\PP^1}(-2)\cong\omega_Z$. For general
$\gamma$ the two factors still restrict to independent linear forms
on $\PP^1$, so only the choice of the nonzero linear form $\delta$
in $U,V,W$ changes. Over $A=K[U,W]$ the lifts
are $1,V$, and $\delta,V\delta$ freely generate $M$ in degrees $1,2$.
Thus $D$ has source $A_{-1}\oplus A_0=K$ and no rows.
Its sole column, indexed by $(V\delta,1)$, contributes $\beta$.

For an example of row reduction, retain the redundant generator
$V^2\delta$ of degree $3$. The relation $V^2\delta-UW\delta=0$ gives
$P=(-UW,0,1)^{\mathsf T}$. In the source basis indexed by
$(V\delta,1),(V^2\delta,U),(V^2\delta,W)$ and target basis $U,W$ we get
\[
 D=\begin{pmatrix}0&1&0\\0&0&1\end{pmatrix}.
\]
The first column is again the only nonpivot column.
\end{example}

\section{Nature and scope}\label{sec:status}
\emph{Recognition.} To test a single pair $(i,\alpha)$ in
Theorem~\ref{th:main}, one can construct the presentation by Gr\"obner
bases and test column dependence by row reduction without examining
later columns or listing $\mathcal B$. We make no complexity claim
for recognition or counting.

\emph{Relation to prior work.} The sign and geometric positivity
interpretation are due to Brion \cite{brion2002positivity}. The
$d=0$ specialization is the classical Schubert structure constant;
Lam gives an explicit counting rule, while Spink--Tewari give a
combinatorially nonnegative formula \cite{splitLam,splitST}. In
$K$-theory, positive rules were previously known for Grassmannians
\cite{buch2002LRgrass}, Pieri products \cite{lenart2007pieri}, and
separated descents \cite{kzjsep}. Yang recently proved positivity for
quantum equivariant $K$-theory of complete flags by expressing
coefficients as Euler characteristics of boundary ideal sheaves on
stable-map stacks \cite{knYang}. The author's recent quantum
Grothendieck work gives positive Pieri formulas and an algorithm for
arbitrary quantum double products \cite{knSamuel}; it does not give the
ordinary-$K$ monomial count here. The present rule handles the
positive-degree $K$-theoretic coefficients $d>0$ as cardinalities of
explicit finite sets of module monomials for arbitrary triples.

\section*{Declaration of generative AI and AI-assisted technologies}
At the author's direction, an AI assistant using the Copilot SDK in
VS Code helped develop the monomial construction, draft the proof and
perform computational checks.

\section*{Software used}
The conic and boundary calculations
in Example~\ref{ex:hand} were checked in SageMath~10.9 \cite{sagemath}
and the product independently in \texttt{schubmult}
(commit \texttt{189d9afef453}) \cite{schubmult,samuelalgorithms}.

\raggedright
\bibliographystyle{amsplain}
\bibliography{formschub,splitting}
\end{document}